\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.55in,textheight=9.45in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,url}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{trunc}}
\newcommand{\T}{^{\top}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Fe}{F_e(3,3;4)}
\newcommand{\B}{\mathcal B}
\begin{document}
\begin{center}
{\LARGE\bfseries A 255-vertex edge Folkman graph\\[3pt]
for triangles\par}
\vspace{10pt}
{\small Zhonghan Wang \quad 12 December 2026}
\end{center}
\begin{abstract}
We construct a $K_4$-free graph on 255 vertices in which every two-colouring
of the edges contains a monochromatic triangle. We insert matchings into
eight parts indexed by $\F_8$ and delete one vertex. To certify the resulting
graph, we put zeros on the missing edges of a translation cover. Every
old triangle still has a sign as its edge sum in a putative avoiding
colouring. Parseval's identity then couples 64 quadratic forms through
a single auxiliary vector. A tensor certificate and an integer
positive-definiteness test refute the full edge-colouring formula.
\end{abstract}

\section{The bound}
Write $G\to(3,3)^e$ if every red--blue colouring of $E(G)$ gives a
monochromatic triangle. The edge Folkman number $\Fe$ is the minimum
order of a finite simple $K_4$-free graph with this property.

\begin{theorem}\label{thm}
The graph $\B$ of Section~\ref{construction} is $K_4$-free and
$\B\to(3,3)^e$. In particular, $\Fe\le 255$.
\end{theorem}

Lange, Radziszowski and Xu~\cite{lrx} proved the bound 786 by adding
a vertex to a circulant of order 785 and using a semidefinite relaxation
of a maximum cut problem. In December 2026, Dhir~\cite{dhir}
reported 271. He deleted the vertices of a $K_{8,8}$ and one further
vertex from a determinant graph of order 288 over the Galois ring
$\mathrm{GR}(4,3)$. His certificate assigns individual weights to triangles.
Version 3 of his paper reports a Lean verification of the same bound.

Dhir's construction suggested our coordinates, and his weighted
triangle identity is the starting point of our proof. Our bound is 16 below his. We start with eight parts of size 32,
insert matchings within parts and delete one vertex. Each new edge contributes eight triangles before deletion. The old edges serve
a second purpose. Their translation orbits give a way to constrain
a colouring globally even after the deletion has broken the symmetry.

The proof is computer-assisted. The accompanying data specify integer
coefficients. We give the identities that they must satisfy and the
finite tests for them. The verification uses no numerical optimisation
and places no symmetry condition on the colouring.

\section{Switching over the field of eight elements}\label{construction}
Put $F=\F_2[z]/(z^3+z+1)$. Encode $a_0+a_1z+a_2z^2$ by
$a_0+2a_1+4a_2$, and put $\pi(a)=(a_1,a_2)$, encoded by $a_1+2a_2$.
Both additions are bitwise exclusive-or. The square root of $a$ is $a^4$.

Start with the 256 triples $(s,u,a)\in F\times F\times\F_2^2$.
The part of a triple is $s$. For $s\ne t$ join $(s,u,a)$ and $(t,v,b)$
precisely when
\begin{equation}\label{old}
 a+b=\pi\left(\frac{u+v}{s+t}+\sqrt{\frac{s}{s+t}}\right).
\end{equation}
These are the \emph{old} edges. Interchanging $s,t$ changes the
square root by $1\in\ker\pi$, so the rule is symmetric.
For every $d\in D_s$ insert the matching
$(s,u,a)\sim(s,u+d,a)$, with the following choices.
\begin{center}
\begin{tabular}{@{}c*{8}{c}@{}}
\toprule
$s$&0&1&2&3&4&5&6&7\\
\midrule
$D_s$&$1,3,5$&$3,5,7$&$1,2,5,6$&$2,4,5$&$1,2,4,7$&$4,6,7$&$1,3,4,6$&$2,3,6,7$\\
\bottomrule
\end{tabular}
\end{center}
Delete $(0,0,0)$ to obtain $\B$. A surviving triple has label $32s+4u+a-1$.

\begin{lemma}\label{graph}
The graph $\B$ has $7\,557$ edges and $31\,880$ triangles, and contains no $K_4$.
\end{lemma}
\begin{proof}
Each vertex has eight old neighbours in each other part, giving
$256\cdot56/2=7\,168$ old edges. There are $28\cdot16=448$ inserted
edges. The deletion removes 56 old and three inserted edges.

Here is why the matching choices work. Each $D_s$ is sum-free, and for
each $s\ne t$ exactly one of $D_s,D_t$ contains $s+t$, by the table.
Thus no triangle lies within a part. For the ends of an inserted edge
of difference $d$, a common neighbour in part $t\ne s$ requires
$\pi(d/(s+t))=0$. This forces $t=s+d$, where the two ends have the
same eight old neighbours. Two of these neighbours could be adjacent
only by an inserted edge of difference $s+t$ in part $t$, by the same
argument with the parts reversed. That matching is absent. Thus no
four-clique can use an inserted edge.

For completeness the finite check covers all edges, including the
old ones. For each edge $i<j$, enumerate $k>j$ adjacent to both ends.
Count one triangle for each such $k$ and test every $l>k$ for adjacency
to all of $i,j,k$. This counts each triangle once and would encounter
every four-clique in increasing order. The counts are $31\,880$ and
zero, respectively (\texttt{check.cpp}).
\end{proof}

\section{A quadratic form from local constraints}\label{local}
Put $m=7\,557$. Suppose that $x\in\{-1,1\}^m$ gives a colouring of
$\B$ without a monochromatic triangle. Edges are in lexicographic order.
For each triangle with edges $i,j,k$, the two clauses
\[
 (X_i\vee X_j\vee X_k),\qquad
 (\neg X_i\vee\neg X_j\vee\neg X_k)
\]
express the condition that the signs are not all equal, with $+1$
representing true. These are all $63\,760$ clauses of the supplied CNF.
Our goal is to construct a positive definite matrix whose quadratic
form is nonpositive at $x$.

\paragraph{Triangles.}
For each triangle $T$ we have $(x_i+x_j+x_k)^2=1$, hence
$x_ix_j+x_jx_k+x_kx_i=-1$. Following Dhir~\cite[Lemma 3]{dhir},
start with diagonal entries $d_e$ and add $w_T$ in both positions of
each off-diagonal pair of edges of $T$. The value at $x$ is
$\sum_e d_e-2\sum_T w_T$. The weights may have either sign.

\paragraph{Pairs of pages.}
For two triangles $uvz,uvw$ sharing the edge $uv$, write
$q_z=x_{uz}+x_{vz}$ and similarly for $q_w$. Both belong to
$\{0,-2x_{uv}\}$. Hence subtracting $2bq_zq_w$ for $b>0$ can only
decrease the value. Each of the $6\,540$ records subtracts $b$ from
four pairs of symmetric entries.

\paragraph{Odd sums.}
In an odd list of signed edge indices let $f_e$ be the number of
positive occurrences of $e$ minus the number of negative ones. Then
$f\T x$ is odd. For weight $v>0$, subtract $vf_ef_g$ from entry
$(e,g)$ for every $e\ne g$. The change in value is
\[
 v\left(\sum_e f_e^2-(f\T x)^2\right)\le v\left(\sum_e f_e^2-1\right).
\]
This accounts for repetitions and cancellations. For example, odd lists
arise by taking an odd multiple of a spine sign and adding the two
other signs on each of several pages.

Call the resulting symmetric matrix $M_0$. Summing the charges on the
$7\,449$ odd lists gives $C$. Direct summation in \texttt{check.cpp} gives
\begin{equation}\label{budget}
\begin{aligned}
x\T M_0x &\le \sum_e d_e-2\sum_T w_T+C\\
 &=3\,824\,691\,945\,072-5\,100\,799\,999\,952+1\,276\,108\,054\,880=0.
\end{aligned}
\end{equation}
\section{Keeping the full translation cover}\label{cover}
Our correction to $M_0$ uses old edges and a scalar diagonal term.
Return to the 256 vertices and their old edges.
Number the unordered pairs of parts lexicographically from zero by
$p(s,t)$. Give an edge of~\eqref{old} the class
\[
 i=4p(s,t)+\pi(c),\qquad c=(u+v)/(s+t).
\]
There are 112 classes. Let $H=\F_2^6$ act by
\[
 (s,u,a)\longmapsto(s,u+A+bs,a+d),
 \qquad h=A+8b+16d
\]
where $A\in F$, $b\in\F_2$, $d\in\F_2^2$ and the expression for $h$
uses integer encodings. Write $\oplus$ for addition in $H$.
This action changes $c$ by $b$, preserving the class and adjacency.
Fixing both ends forces $b(s+t)=0$ and then $b=A=d=0$.
For fixed parts and $\pi(c)$ there are two choices of $c$, eight of
$u$ and four of $a$. Thus each class is one free orbit of size 64.
Use the lexicographically first edge with even encoding of $c$ as origin.

Write $x_i(h)$ for the sign at translate $h$ of origin $i$, using zero
when that edge was deleted. No inserted edge occurs here. Form 560
functions $f_r$ on $H$. The first 112 are $x_i$ themselves. Each
remaining row is a translated triangle sum
\[
 f_r(h)=\sum_{\ell=1}^3 x_{i_\ell}(h\oplus h_\ell),
 \qquad i_1<i_2<i_3,\quad h_1=0 .
\]
Indeed, sort the edges of each old triangle by class and add the first
offset to all three. Direct enumeration gives 448 distinct rows, each
with all 64 translates, covering the $28\,672$ old triangles.
Order these rows lexicographically by the signed triples
$(\chi_8(h_\ell)(i_\ell+1))_{\ell=1}^3$.
An intact triangle has sum $\pm1$ by hypothesis. A triangle through
the deleted vertex has just one surviving edge, so its sum is also
$\pm1$. Thus $t_r=\sum_h f_r(h)^2$ is 64 for every triangle row.
Each class meeting part 0 loses two edges, one per lift of $\pi(c)$.
Thus $t_r=62$ on the first 28 edge rows and 64 on the other 84.

For $j\in H$ let $\chi_j(h)=(-1)^{j\cdot h}$, using the binary dot
product, and put $y^j_i=64^{-1}\sum_h\chi_j(h)x_i(h)$.
Let $S_j$ have the identity in its first 112 rows and entries
$\chi_j(h_\ell)$ in columns $i_\ell$ of each triangle row, zero elsewhere.
Translation multiplies the Fourier coefficient by the corresponding
character, so the coefficient of $f_r$ at $j$ is $(S_jy^j)_r$.
Parseval gives
\begin{equation}\label{parseval}
 64\sum_{j\in H} ((S_jy^j)_r)^2=t_r\qquad (0\le r<560).
\end{equation}

\section{A tensor certificate}\label{tensor}
Use the integer matrices in \texttt{B255.tensor.gz} without rescaling.
There is one symmetric matrix $A_r$ of order 21 per row, one symmetric
matrix $J_j$ of order 112 per frequency (some recovered by signed permutations),
and a $112\times21$ matrix $U$ with $U\T U=48I$. Set
$\rho=39\,177\,636\,776$. We require
\begin{align}
 \sum_r t_r A_r &\preceq \rho I, \label{fee}\\
 P_j(a,v)&:=\sum_r(a\T A_r a)((S_jv)_r)^2+
       \norm{a}^2v\T J_jv\ \ge 0. \label{mode}
\end{align}
Here $\preceq$ denotes the positive semidefinite order. In~\eqref{mode}
take $a\in\R^{21}$ and $v\in\R^{112}$ arbitrary except at $j=8$,
where we require $a$ and $U\T v$ to be linearly dependent.
Character 8 reads the bit $b$ that changes $c$ by 1.
The matrices $A_r$ need not be positive. Their weighted sum controls
the cost of using different quadratic forms at different frequencies.

\newpage
\begin{lemma}\label{global}
Under \eqref{fee} and \eqref{mode}, any avoiding colouring satisfies
$\sum_j(y^j)\T J_j y^j\ge-\rho/64$.
\end{lemma}
\begin{proof}
Choose $a=U\T y^8$ if this is nonzero. Otherwise take any nonzero
$a$, since the zero vector is dependent with every $a$. Use this
\emph{same} $a$ in all 64 inequalities with $v=y^j$. By~\eqref{parseval},
\[
 0\le\sum_j P_j(a,y^j)
 =\frac{1}{64}a\T\Big(\sum_r t_r A_r\Big)a
   +\norm{a}^2\sum_j(y^j)\T J_j y^j .
\]
Apply~\eqref{fee} and divide by $\norm{a}^2$.
\end{proof}

\paragraph{Verifying the frequency inequalities.}
For each representative $j\in\{0,1,8,16,17,24\}$ the data give a square
matrix $V$ of order 112 with $V\T V=4I$. Write $v=Vw/2$, $X=S_jV$
and $R=V\T U$. With $X_r$ denoting row $r$, the matrix
\[
 G=\sum_r A_r\otimes(X_r\T X_r)+I_{21}\otimes(V\T J_jV)
\]
has value $4P_j(a,v)$ on $a\otimes w$. This representation leaves
freedom to change the matrix away from the tensors under consideration.

First, only at $j=8$, add to entry $((i,p),(k,z))$ the quantity
\[
 \frac{25q}{8}\big(\delta_{ik}(RR\T)_{pz}-R_{pk}R_{zi}\big),
 \qquad q=10^8 .
\]
Its contribution is $25q/8$ times
$\norm{a}^2\norm{R\T w}^2-(a\T R\T w)^2$, which vanishes since
$R\T w=2U\T v$ on this change of variables and the required vectors
are dependent. Second, for every record $(i,p,k,z,c)$ add $4c$ at
$((i,p),(k,z))$ and subtract $4c$ at $((i,z),(k,p))$, making both
changes also in the transposed positions. Their net contribution is
$8c(a_iw_p a_kw_z-a_iw_z a_kw_p)=0$.

The corrected matrices have order $2\,352$. Joining indices with a
nonzero off-diagonal entry splits each matrix into eight blocks.
Section~\ref{integer} checks positivity block by block.
To pass from a representative $j$ to $h$, the checker verifies signed
permutation matrices $P,Q$ and a row permutation $\sigma$ satisfying
\[
 (S_j P)_{\sigma(r),*}=\pm(S_h)_{r,*},\qquad
 Q\T A_{\sigma(r)}Q=A_r,\qquad J_h=P\T J_j P .
\]
Thus $P_h(a,v)=P_j(Qa,Pv)$. The sign may vary by row because the
row value is squared. Frequency 8 is checked directly and cannot
represent another frequency. The permutations act on the inequalities,
without identifying any two colouring variables.

\section{Integer verification and conclusion}\label{integer}
For a symmetric integer matrix $N$ of order $b$ and divisor $d>0$ put
$T_d(N)=\tr(N/d)-bI$, truncating entrywise towards zero.
Every row of the rounding error has absolute sum less than $b$, so
$T_d(N)\preceq N/d$. For any integer test matrix $M$ we generate a
lower triangular integer $L$ and check
\begin{equation}\label{test}
 E=s^2(M-hI)-LL\T,\qquad \max_i\sum_k |E_{ik}|<hs^2 .
\end{equation}
Indeed $hs^2 I+E$ is positive definite by strict diagonal dominance,
and adding $LL\T$ proves $M\succ0$. The checker rounds each off-diagonal
Cholesky quotient to the nearest integer, with ties away from zero,
and takes the floor of each diagonal square root.

For \eqref{fee} test $T_{10000}(\rho I-\sum_r t_r A_r)$ with
$(h,s)=(100,16\,384)$. The maximum is
$8\,383\,776<26\,843\,545\,600$. For each corrected block $N$ test $T_{40}(N)$
with $(h,s)=(2\,000,16\,384)$. All tests pass. The table gives the maxima over the eight blocks
against the threshold $536\,870\,912\,000$.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$j$&Corrections&Largest order&Maximum absolute row sum\\
\midrule
0  &162792&300&$15\,822\,326\,703$\\
1  &163367&300&$16\,874\,313\,893$\\
8  &152880&336&$29\,740\,318\,311$\\
16 &0     &294&$15\,258\,456\,576$\\
17 &163272&306&$16\,790\,032\,493$\\
24 &163464&294&$15\,026\,901\,841$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm}]
By Lemma~\ref{graph} it remains to rule out $x$. Define $D$ on
surviving old edge pairs $e=(i,u)$, $f=(k,v)$ in orbit coordinates by
\[
 D_{ef}=\sum_{j\in H}\chi_j(u\oplus v)(J_j)_{ik},
\]
and set all other entries to zero. Expanding the Fourier coefficients
and applying Lemma~\ref{global} yields
\[
 x\T D x=64^2\sum_j (y^j)\T J_j y^j\ge -64\rho .
\]
Take $c=5\,334\,547$ and $\lambda=\lceil c\rho/(mq)\rceil=276\,559$.
Since $x\T x=m$, equation~\eqref{budget} gives
\[
 M_* = M_0-\frac{cD}{64q}-\lambda I,\qquad
 x\T M_* x\le c\rho/q-m\lambda\le0 .
\]
The matrix actually checked is
\[
 M=M_0-\tr\left(\frac{cD}{64q}\right)-(\lambda+m)I\preceq M_* ,
\]
by the same absolute row error bound. Test~\eqref{test} gives
\[
 1\,222\,772\,155\,121 < 14\,495\,514\,624\,000
       =24\,000\cdot24\,576^2 .
\]
Thus $0<x\T Mx\le x\T M_*x\le0$, a contradiction.
\end{proof}

\paragraph{Reproduction.}
Run \texttt{./verify.sh B255} from the package root with a POSIX shell,
\texttt{gzip}, \texttt{cmp}, \texttt{mktemp} and a C++17 compiler such
as GCC or Clang with 128-bit integer support. The script regenerates the graph
and CNF, compares both byte for byte, and checks the supplied integers.
The file \texttt{README.md} specifies the ordering of all data.
The final UNSAT verdict certifies the algebraic contradiction above.

\paragraph{Contributions.} Zhonghan Wang directed the investigation and checked the 255-vertex construction and the argument that the integer certificate rules out every avoiding colouring. He takes responsibility for the results. OpenAI Codex assisted with proof development, implementation and testing, and drafted the manuscript. The computational evidence accompanies this preprint. It has not been peer reviewed.

\end{document}